\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,geometry}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\F}{\mathbb{F}}\newcommand{\SL}{\mathrm{SL}}\newcommand{\tr}{\operatorname{tr}}
\title{Escape from subgroups and a spectral gap modulo primes\\ for the continued-fraction semigroup of $\SL_2(\F_2[T])$}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{Version 2. Change from version 1: Corollary~\ref{exp} was stated without its main term $-F_d/(|P|^2-1)$; the corrected statement and proof are given below. Theorems~\ref{A} and~\ref{B} are unchanged.}
\begin{document}\maketitle
\begin{abstract}
Let $A=\F_2[T]$ and let $M_c=\left(\begin{smallmatrix}c&1\\1&0\end{smallmatrix}\right)$, $c$ a polynomial of degree $1$ or $2$; products of these six matrices are the matrices of continued fractions with partial quotients of degree at most two. We prove two statements about the reduction of these products modulo square-free polynomials $Q$ prime to $T(T+1)$. (A) Non-concentration: the weighted random walk gives to every coset of every proper subgroup $H$ of $G_Q=\prod_{P\mid Q}\SL_2(A/P)$ a mass at most $C[G_Q:H]^{-\varepsilon}$, with absolute constants; no condition is imposed on the degrees of the prime factors, which may be equal and may have arbitrary divisors. (B) Spectral gap modulo primes: for every irreducible $P$ of sufficiently large degree, the sum of $\beta(M_w)$ over the words $w$ of degree $d$ has norm at most a constant times $|P|^{3/10}(1+\eta)^{-d}$ times the number of words, for every non-trivial irreducible representation $\beta$ of $\SL_2(A/P)$. The proof of (A) rests on two elementary facts: traces compatible with a subfield or with a field isomorphism lie in a subring of $A$ whose degrees form a numerical semigroup of large genus, and three distinct words of the same degree cannot lie on a common axis of the Bruhat--Tits tree. (B) follows from (A), the product theorem of Pyber--Szab\'o and Breuillard--Green--Tao and the Bourgain--Gamburd method. Nothing in this note has been checked by a third party.
\end{abstract}

\section{Statements}
\subsection{Notation}
$A=\F_2[T]$, $K=\F_2(T)$, $|x|=2^{\deg x}$. A \emph{letter} is a polynomial of degree $1$ or $2$ (six letters); a \emph{word} $w=c_1\cdots c_r$ has degree $\deg w=\sum\deg c_i$ and matrix $M_w=M_{c_1}\cdots M_{c_r}\in\SL_2(A)$ (determinant $1$ in characteristic $2$), where $M_c=\left(\begin{smallmatrix}c&1\\1&0\end{smallmatrix}\right)$ for any polynomial $c$. Then
\[M_w=\begin{pmatrix}K(w)&K(w^-)\\K(w_f)&K(w_f^-)\end{pmatrix},\]
where $K$ is the continuant and $w^-$ (resp.\ $w_f$) is $w$ without its last (resp.\ first) letter. $K(w)$ is monic of degree $\deg w$, the other entries have smaller degree, and $w\mapsto M_w$ is injective (the continued fraction expansion of $K(w)/K(w_f)$ is unique). $W_\ell$ is the set of words of degree $\ell$ and $F_\ell=|W_\ell|=2^\ell\,\mathrm{Fib}(\ell+1)$, so that, with $\varphi_0=(1+\sqrt5)/2$ and $z_0=1/(2\varphi_0)$,
\begin{equation}\label{F}2^\ell\varphi_0^{\ell-1}\le F_\ell\le z_0^{-\ell}=(2\varphi_0)^\ell .\end{equation}
Since $2z_0+4z_0^2=1$, $\mu=\sum_cz_0^{\deg c}\delta_{M_c}$ (sum over the six letters) is a probability measure on $\SL_2(A)$; $\mu^{(n)}$ is the law of $M_w$ for a word of $n$ letters weighted by $z_0^{\deg w}$. For $Q\in A$ square-free and prime to $T(T+1)$ let $G_Q=\prod_{P\mid Q}\SL_2(A/P)$ and let $\mu_Q$ be the image of $\mu$. Each factor is $\SL_2(\F_q)$ with $q=|P|\ge4$ even, a non-abelian simple group.

\subsection{Results}
\begin{theorem}[non-concentration]\label{A} There are absolute constants $\varepsilon_0>0$ and $C_0$ such that, for every square-free $Q$ prime to $T(T+1)$, every proper subgroup $H<G_Q$, every $g\in G_Q$ and every $n\ge\log_2|G_Q|$,
\[\mu_Q^{(n)}(gH)\ \le\ C_0\,[G_Q:H]^{-\varepsilon_0}.\]
\end{theorem}
\begin{theorem}[spectral gap modulo primes]\label{B} There are absolute constants $\eta>0$, $C$ and $L_0$ such that, for every irreducible $P$ of degree $\ge L_0$, every non-trivial irreducible representation $\beta$ of $\SL_2(A/P)$ and every $d\ge1$,
\[\Bigl\|\sum_{w\in W_d}\beta(M_w)\Bigr\|_{\mathrm{op}}\ \le\ C\,|P|^{3/10}\,(1+\eta)^{-d}\,F_d .\]
\end{theorem}
\begin{corollary}\label{exp} With the same constants, for $\deg P\ge L_0$, $a\not\equiv0\pmod P$ and $d\ge1$,
\[\Bigl|\sum_{w\in W_d}(-1)^{\operatorname{res}(aK(w)/P)}+\frac{F_d}{|P|^2-1}\Bigr|\le C\,|P|^{13/10}(1+\eta)^{-d}F_d ,\]
where $\operatorname{res}$ is the coefficient of $T^{-1}$.
\end{corollary}
\noindent\emph{Status and scope.} The proofs are written in full below, except for the results quoted from the literature (the classification of subgroups of $\SL_2(\F_q)$, the product theorem, the Balog--Szemer\'edi--Gowers lemma in the form of Bourgain and Gamburd). The constants are not explicit: $C_0$ and $L_0$ come from a crude bound for the divisor function and are very large; when $\deg P$ is a prime number the proof of Theorem~\ref{B} needs only $\deg P\ge29$ for the non-concentration input. The method uses that the alphabet is ``fat'': $(2\varphi_0)^2>8$. Theorem~\ref{B} concerns one specific semigroup; it says nothing about prime powers, and for square-free moduli with several prime factors we only have a conditional statement (Section~\ref{sqf}). These results do not prove that every polynomial is a continuant of a word (the conjecture of Mesirov and Sweet \cite{MS}), which remains open; see \cite{PP,D1} for density results.

\noindent\emph{Related work.} Expansion for congruence quotients of subgroups of $\SL_2(\F_p[t])$ was obtained by Bradford \cite{Br} for $p\ge3$ and square-free moduli whose prime factors have distinct prime degrees, and by Longo and Salehi Golsefidy \cite{LSG} for $p>5$ and distinct degrees without small prime factors, the last condition being used to avoid subfield type subgroups; Becker and Breuillard \cite{BB} discuss the case of all prime ideals in positive characteristic as open in general. Here the subfield and the diagonal subgroups are handled for one explicit semigroup in characteristic $2$ by Lemma~\ref{sg}. The author has searched the literature in a targeted way only and cannot exclude prior work.

\noindent\emph{Production.} The mathematical content, the computations and the writing of this note were produced by Claude (Anthropic) under the author's direction. Nothing has been checked by a third party.

\section{Three identities}
Let $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. For all polynomials $a,b$ (direct computation in characteristic $2$):
\begin{equation}\label{id}M_a^{-1}=JM_aJ,\qquad M_aJM_b=M_{a+b},\qquad M_aM_1M_b=M_{a+1}M_{b+1}.\end{equation}
Hence $M_w^{-1}=JM_{\tilde w}J$, where $\tilde w$ is $w$ reversed; and $M_w$ is symmetric if and only if $w=\tilde w$ (transposition reverses the product, and $w\mapsto M_w$ is injective). More generally, a product $M_{g_1}\cdots M_{g_r}$ with all $\deg g_i\ge1$ determines the sequence $(g_i)$.

\section{Traces in a subring}
\begin{lemma}[semigroup]\label{sg} Let $E\subset A$ be a subring containing $\F_2$, of finite codimension $\gamma$ as an $\F_2$-vector space. For every $\ell\le2\gamma-1$,
\[\dim_{\F_2}\{u\in E:\deg u\le\ell\}\le\lfloor\ell/2\rfloor+1 .\]
\end{lemma}
\begin{proof} The set $S$ of degrees of non-zero elements of $E$ contains $0$ and is stable under addition; filtering by the degree, $\dim\{u\in E:\deg u\le\ell\}=\#(S\cap[0,\ell])$ and $\mathbb N\setminus S$ has exactly $\gamma$ elements $g_1<\dots<g_\gamma$. We have $g_i\le2i-1$: otherwise $[1,g_i-1]$ contains at least $i$ elements $s$ of $S$, and the $g_i-s$ are $i$ distinct elements of $\mathbb N\setminus S$ smaller than $g_i$. So $[1,\ell]$ contains at least $\lfloor(\ell+1)/2\rfloor$ gaps when $\ell\le2\gamma-1$.
\end{proof}
The subrings we use are the following. Let $P_1,\dots,P_r$ be distinct irreducibles, $L_i=\deg P_i$. (i) \emph{Subfield}: for a proper subfield $\F'\subset A/P_i$ of degree $L_i'$, $\{u:u\bmod P_i\in\F'\}$ has codimension $L_i-L_i'\ge L_i/2$. (ii) \emph{Diagonal}: for a set $b$ of indices with the same $L_i=L_b$ and field isomorphisms $\sigma_{j}:A/P_{j_0}\to A/P_j$ ($j\in b$, $j_0\in b$ fixed), $\{u:u\bmod P_j=\sigma_j(u\bmod P_{j_0})\ \forall j\in b\}$ has codimension $(|b|-1)L_b$. By the Chinese remainder theorem, an intersection of such subrings over disjoint sets of primes has codimension the sum of the codimensions.

For $D\ge0$ let $\tau^*(D)$ be the largest number of monic divisors of a non-zero polynomial of degree $\le D$. For every $j\ge1$, $\tau^*(D)\le2^{D/(j+1)}(D+1)^{\Pi_j}$, $\Pi_j$ being the number of irreducibles of degree $\le j$; so $\tau^*(D)=2^{o(D)}$.
\begin{lemma}[multiplicity of a trace]\label{mult} Let $t\in A$. For $n\ge2$ there are at most $2^{n-1}\tau^*(2n-2)$ words $W\in W_n$ with $\tr M_W=t$, and for $n\ge3$ at most $2^n\tau^*(2n-2)$ words $W\in W_n$ with $\tr(JM_W)=t$.
\end{lemma}
\begin{proof} Write $M_W=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$; $a$ is monic of degree $n$, $\deg d\le n-2$, and $bc=ad+1$. If $a+d=t$, then $bc=d(d+t)+1$, which is non-zero ($d=0$ gives $1$; otherwise $\deg d(d+t)\ge n$); there are $2^{n-1}$ choices for $d$, then $b$ is a monic divisor of $d(d+t)+1$, of degree $\le2n-2$, and determines $c$. If $b+c=t$ (the trace of $JM_W$): $b=K(W^-)$ is monic of degree $n-1$ or $n-2$ (at most $2^n$ choices), $c=b+t$, and $a$ is a monic divisor of $bc+1$, non-zero because $\deg b\ge1$ for $n\ge3$; $a$ determines $d$.
\end{proof}
\begin{lemma}[fusion]\label{fus} Let $u_1,u_2$ be two words of the same degree $m\ge4$ with distinct first letters. Then $M_{u_1}^{-1}M_{u_2}=J\,M_W$ for a word $W$ of degree $n\in[2m-4,2m-1]$, and a given $W$ arises from at most $12n$ pairs $(u_1,u_2)$.
\end{lemma}
\begin{proof} Write $u_1=c\,s$, $u_2=c'\,s'$ with $c\ne c'$. By \eqref{id}, $M_{u_1}^{-1}M_{u_2}=JM_{\tilde s}\,(M_cJM_{c'})\,M_{s'}=JM_{\tilde s}M_{c+c'}M_{s'}$. If $\deg(c+c')\ge1$, $c+c'$ is a letter and $W=\tilde s\,(c+c')\,s'$. If $c+c'=1$, then $\deg c=\deg c'$, $s$ and $s'$ are non-empty, and by \eqref{id} $W$ is obtained from $\tilde s\,s'$ by adding $1$ to the last letter of $\tilde s$ and to the first letter of $s'$, which remain letters. The degree of $W$ is $2m-\deg c-\deg c'+\deg(c+c')$ in the first case and $2m-2\deg c$ in the second. Conversely $W$, the position of the fused letter (or of the cut) and the type determine $(u_1,u_2)$ up to the choice of $c$: at most $2\cdot6$ choices per position.
\end{proof}
\begin{proposition}[pairs]\label{pairs} Let $E$ be as in Lemma~\ref{sg} and $4\le\ell\le\gamma$. The number of pairs $(w_1,w_2)\in W_\ell^2$ with $\tr(M_{w_1}^{-1}M_{w_2})\in E$ is at most $C_1F_\ell+C_2\,\ell\,\tau^*(4\ell)\,8^\ell$, with absolute $C_1,C_2$. Consequently, for every $\kappa<\log_2(\varphi_0/\sqrt2)=0.194\ldots$ there is $\ell_0(\kappa)$ such that, for $\ell_0\le\ell\le\gamma$, a set $S\subset W_\ell$ with $\tr(M_w^{-1}M_{w'})\in E$ for all $w,w'\in S$ has at most $2^{-\kappa\ell}F_\ell$ elements.
\end{proposition}
\begin{proof} Let $p$ be the longest common prefix of $w_1,w_2$, of degree $j$, and $w_i=pu_i$, so that $M_{w_1}^{-1}M_{w_2}=M_{u_1}^{-1}M_{u_2}$ and $m=\ell-j$ is the degree of $u_1,u_2$. Pairs with $m\le3$: at most $C_1F_\ell$. If $m\ge4$, the $u_i$ are non-empty with distinct first letters and Lemma~\ref{fus} gives $W$ of degree $n\in[2m-4,2m-1]$ with $t=\tr(JM_W)\in E$ of degree $\le n-1\le2\gamma-1$. By Lemma~\ref{sg} there are at most $2^{(n+1)/2}$ possible $t$, and by Lemma~\ref{mult} at most $2^n\tau^*(2n-2)$ words $W$ for each; each $W$ comes from at most $12n$ pairs $(u_1,u_2)$, and there are $F_j$ prefixes. Since $n\le2(\ell-j)-1$, the total is at most $C\,\ell\,\tau^*(4\ell)\sum_jF_j8^{\ell-j}$, and $F_j8^{-j}\le(2\varphi_0/8)^j$ by \eqref{F}. For the consequence, $|S|^2$ is at most the number of pairs, $F_\ell^2\ge(2\varphi_0)^{2\ell}/\varphi_0^2$ by \eqref{F}, and $8/(2\varphi_0)^2=(\sqrt2/\varphi_0)^2$.
\end{proof}

\section{Three words}
Let $F=\F_2((1/T))$ and let $\|g\|$ be the largest degree of an entry of $g\in\SL_2(F)$. We use the Bruhat--Tits tree of $\SL_2(F)$ \cite{Se}: if $o$ is the vertex fixed by $\SL_2(\F_2[[1/T]])$, then $d(o,go)=2\|g\|$; an element whose eigenvalues lie in $F$ and have absolute value $\ne1$ is hyperbolic, with an axis joining its two fixed ends.
\begin{lemma}[three words]\label{trois} Let $w_1,w_2,w_3$ be three distinct words of the same degree $D$, $X=M_{w_1}^{-1}M_{w_2}$ and $Y=M_{w_1}^{-1}M_{w_3}$. If $\tr X\ne0$ and $\tr Y\ne0$, then $X$ and $Y$ have no common eigenvector over an algebraic closure of $K$.
\end{lemma}
\begin{proof} Suppose $x$ is a common eigenvector. It is not rational over $K$: a rational eigenvalue of an element of $\SL_2(A)$ is a unit of $A$, hence $1$, and then the trace is $0$. As $\tr X\ne0$, the eigenvalues $\lambda,\lambda^{-1}$ of $X$ are distinct and generate a separable quadratic extension of $K$; the conjugate $\bar x\ne x$ is also a common eigenvector, so $X$ and $Y$ commute and $Y\in K[X]$.

\emph{Case $\deg\tr X\ge1$.} With $t=\tr X$, the equation $\lambda^2+t\lambda+1=0$ has its roots in $F$ (put $\lambda=tu$, $u^2+u=t^{-2}$, and $|t^{-2}|<1$), of absolute values $|t|^{\pm1}$: $X$ is hyperbolic with axis $\mathcal A$ joining $x,\bar x\in\mathbb P^1(F)$. The trace of $Y$ is not $1$: its eigenvectors would be defined over $\F_4(T)$, and $\mathbb P^1(\F_4(T))\cap\mathbb P^1(F)=\mathbb P^1(K)$. So $\deg\tr Y\ge1$ and $Y$ is hyperbolic with the same axis. The element $X^{-1}Y=M_{w_2}^{-1}M_{w_3}$ fixes $x\ne\bar x$; if it did not translate $\mathcal A$ its trace would be $0$ or $1$; $1$ is excluded as above and $0$ would give a non-trivial unipotent element with two eigendirections. Hence the signed translation lengths of $1,X,Y$ along $\mathcal A$ are three distinct integers. The points $o,Xo,Yo$ are at the same distance $h$ from $\mathcal A$ and their projections are at three distinct positions. Let $p=M_{w_1}^{-1}o$, at distance $h_p$ from $\mathcal A$. For a point $q$ at distance $h$ from $\mathcal A$, $d(p,q)=h_p+h+\delta$ if the projections of $p$ and $q$ are at distance $\delta\ge1$, and $d(p,q)\le h_p+h$ if they coincide. So three distinct positions cannot give the same distance three times. But $d(p,o)=2\|M_{w_1}\|$, $d(p,Xo)=2\|M_{w_2}\|$ and $d(p,Yo)=2\|M_{w_3}\|$ are all equal to $2D$: a contradiction.

\emph{Case $\tr X=1$.} By the first case with the roles of $w_2,w_3$ exchanged, $\deg\tr Y\ge1$ is impossible, so $\tr Y=1$. Then $X^2+X+1=0$, $K[X]\simeq\F_4(T)$, and $Y\in K[X]$ is a root of $y^2+y+1$, hence $Y\in\{X,X^2\}$, and $Y=X^2$ because $w_2\ne w_3$. Thus $M_{w_1}+M_{w_2}+M_{w_3}=M_{w_1}(1+X+X^2)=0$; but the upper left entries are three monic polynomials of degree $D$, whose sum is non-zero.
\end{proof}
\begin{lemma}[trace zero]\label{tn} For two distinct words of the same degree, $\tr(M_{w_1}^{-1}M_{w_2})=0$ if and only if $w_2$ is obtained from $w_1$ by replacing exactly one letter by a letter of the same degree. For $w_1\in W_\ell$ there are at most $3\ell/2$ such $w_2$.
\end{lemma}
\begin{proof} Write $w_1=p\,a\,s$, $w_2=p\,a'\,s'$ with $a\ne a'$ and put $g=a+a'$. By \eqref{id}, $M_{w_1}^{-1}M_{w_2}=JM$ with $M=M_{\tilde s}M_gM_{s'}$, and $\tr(JM)$ is the sum of the off-diagonal entries of $M$: it vanishes if and only if $M$ is symmetric, i.e.\ $M_{\tilde s}M_gM_{s'}=M_{\tilde s'}M_gM_s$. If $\deg g\ge1$ this means that the sequence $U=(\tilde s,g,s')$ is a palindrome. If $s,s'$ have the same length, $s=s'$. Otherwise, say $s'$ is longer: the palindrome forces $s'=(m',g,s)$ with $m'$ a palindrome, so $\deg a=\deg m'+\deg g+\deg a'$ by equality of the degrees of the two words; this forces $\deg a=2$, $\deg a'=\deg g=1$, whereas $g=a+a'$ would then have degree $2$. If $g=1$, then $\deg a=\deg a'$ and $\deg s=\deg s'$; if $s$ is empty so is $s'$; otherwise \eqref{id} replaces $(\tilde s,1,s')$ by $(\widetilde{s_+},s'_+)$, where $s_+$ is $s$ with $1$ added to its first letter; this sequence must be a palindrome, and unequal lengths would give $s'_+=(m,s_+)$ with $m$ non-empty, against $\deg s=\deg s'$. So $s=s'$ in all cases, which forces $\deg a=\deg a'$; the converse is clear. A letter of degree $1$ has one substitute and a letter of degree $2$ has three: the count is $n_1+3n_2\le3\ell/2$.
\end{proof}
\begin{proposition}[cosets of soluble subgroups]\label{sol} Let $P_i$ ($i\in I$) be distinct irreducibles of total degree $L_I>12\ell$, and for each $i\in I$ let $B_i\le\SL_2(A/P_i)$ be contained in a Borel subgroup or in the normaliser of a torus. Every coset of $\prod_{i\in I}B_i$ in $\prod_{i\in I}\SL_2(A/P_i)$ contains the matrices of at most $2+3\ell/2$ words of degree $\ell$.
\end{proposition}
\begin{proof} Fix $w_1$ in the coset; for any other word $w$ of the coset, $X_w=M_{w_1}^{-1}M_w$ has entries of degree $\le2\ell$ and lies in $B_i$ modulo $P_i$ for each $i$. For two such words $w,w'$ let
\[f=\tr X_w\cdot\tr X_{w'}\cdot\tr[X_w,X_{w'}],\qquad\deg f\le2\ell+2\ell+8\ell .\]
Then $f\equiv0\pmod{P_i}$ for every $i\in I$: in a Borel subgroup a commutator is unipotent, of trace $0$; in the normaliser $N$ of a torus $T$ (of odd order, $[N:T]=2$), either both elements lie in $T$ and commute, or one of them lies in $N\setminus T$, hence has order $2$ and trace $0$. So $f$ is divisible by $\prod_{i\in I}P_i$, of degree $L_I>\deg f$, and $f=0$. If $\tr X_w\ne0$ and $\tr X_{w'}\ne0$ then $\tr[X_w,X_{w'}]=0$, i.e.\ $X_w$ and $X_{w'}$ have a common eigenvector, which contradicts Lemma~\ref{trois}. Hence at most one $w$ has $\tr X_w\ne0$, and the others are counted by Lemma~\ref{tn}.
\end{proof}

\section{Proper subgroups of the product, and proof of Theorem~\ref{A}}
\begin{lemma}[reduction]\label{red} Let $G=\prod_{i\in\Omega}G_i$, $G_i=\SL_2(\F_{q_i})$ with $q_i\ge4$ even. Every proper subgroup $H<G$ is contained in a proper subgroup
\[K=\prod_{i\in I}M_i\times\prod_bD_b ,\]
where $I\subset\Omega$; each $M_i<G_i$ is contained in a Borel subgroup, in the normaliser of a torus, or is conjugate to $\SL_2$ of a proper subfield; the $b$ form a partition of $\Omega\setminus I$ into blocks of indices with the same $q_i$; and $D_b=\{(\alpha_j(x))_{j\in b}\}$ for isomorphisms $\alpha_j$. Moreover $[G:K]\ge[G:H]^{1/3}$.
\end{lemma}
\begin{proof} Let $I$ be the set of $i$ for which the projection $\pi_i(H)$ is proper. By Dickson's classification \cite[II.8.27]{Hup}, a proper subgroup of $\SL_2(\F_q)$, $q$ even, is contained in a Borel subgroup (elementary abelian $2$-groups, their extensions by cyclic groups, $A_4$), in the normaliser of a torus (cyclic groups of odd order, dihedral groups), or is conjugate to $\SL_2$ of a proper subfield; and its index is at least $q+1>|\SL_2(\F_q)|^{1/3}$. On $J=\Omega\setminus I$, $D=\pi_J(H)$ projects onto every factor. Say $j\sim k$ if $j=k$ or the projection of $D$ to $G_j\times G_k$ is not onto; by Goursat's lemma and simplicity it is then the graph of an isomorphism, so $\sim$ is an equivalence relation and the projection of $D$ to a block is a diagonal subgroup. If $R$ contains one index of each block, the projection of $D$ to $\prod_{R}G_j$ is onto every pair of factors, hence onto: by induction on $|R|$ the projection to all factors of $R$ but one, say $r$, is onto; for $x_1,\dots,x_k\in G_r$ ($k=|R|-1$) choose elements $h_j$ of the projection with $j$-th coordinate $1$ and $r$-th coordinate $x_j$ (possible since the projection to $G_j\times G_r$ is onto); the iterated commutator $[\dots[[h_1,h_2],h_3],\dots,h_k]$ is trivial outside $r$ and equals $[\dots[x_1,x_2],\dots,x_k]$ at $r$, and such commutators generate the perfect group $G_r$ (for $k=1$ there is nothing to prove). It follows that $D=\prod_bD_b$. Now $H\subset\prod_{i\in I}\pi_i(H)\times D$, and $K$ is proper, otherwise $I=\emptyset$ and all blocks are singletons, so that $H=G$. Finally $[G:H]\le|G|/|D|=\prod_{i\in I}|G_i|\prod_b|G_b|^{|b|-1}$ while $[G:K]\ge\prod_{i\in I}|G_i|^{1/3}\prod_b|G_b|^{|b|-1}$.
\end{proof}
\begin{lemma}[from words of fixed degree to convolutions]\label{conv} Let $K\le G_Q$ and $\ell\ge1$. Suppose that every coset of every conjugate of $K$ contains the matrices of at most $pF_\ell$ words of degree $\ell$ and at most $pF_{\ell+1}$ words of degree $\ell+1$. Then $\mu_Q^{(n)}(gK)\le2(\ell+1)\,p$ for every $g$ and every $n\ge\ell+1$.
\end{lemma}
\begin{proof} A word $w$ of $n\ge\ell+1$ letters has degree $\ge\ell+1$; its shortest prefix $u$ of degree $\ge\ell$ has degree $\ell$ or $\ell+1$ and at most $\ell+1$ letters; write $w=us$. The condition $M_w\in gK$ reads $M_u\in gM_s^{-1}\cdot M_sKM_s^{-1}$. For a fixed number $j$ of letters of $u$, summing over $s$ (total weight $1$) the weights $z_0^{\deg u}$ of the admissible $u$ gives at most $z_0^\ell pF_\ell+z_0^{\ell+1}pF_{\ell+1}\le2p$ by \eqref{F}; then sum over $j\le\ell+1$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{A}] Let $H<G_Q$ be proper and $K$ as in Lemma~\ref{red}. Let $K_s\supset K$ be defined by the constraints of $K$ at the indices where $M_i$ is in a Borel subgroup or in the normaliser of a torus (no constraint elsewhere), and $K_t\supset K$ by the remaining constraints (subfields and diagonals). Then $[G_Q:K]=[G_Q:K_s][G_Q:K_t]$, so one of the two indices is at least $[G_Q:K]^{1/2}\ge[G_Q:H]^{1/6}$, and $\mu_Q^{(n)}(gH)\le\min(\mu_Q^{(n)}(gK_s),\mu_Q^{(n)}(gK_t))$. The classes of subgroups involved are stable under conjugation.

\emph{Soluble part.} Let $L_s$ be the total degree of the primes constrained in $K_s$; $[G_Q:K_s]\le2^{3L_s}$. If $L_s>24$, let $\ell\ge1$ be the largest integer with $12(\ell+1)<L_s$. By Proposition~\ref{sol}, cosets of conjugates of $K_s$ contain at most $2+3(\ell+1)/2$ words of degree $\ell$ or $\ell+1$, and Lemma~\ref{conv} with \eqref{F} gives $\mu_Q^{(n)}(gK_s)\le C\ell^2(2\varphi_0)^{-\ell}\le C'2^{-L_s/8}\le C'[G_Q:K_s]^{-1/24}$ for $n\ge\ell+1$. If $L_s\le24$ the bound $1\le8\,[G_Q:K_s]^{-1/24}$ is trivial.

\emph{Trace part.} The trace of an element of $\SL_2(\F')$, or of a conjugate, lies in $\F'$, and $\tr\alpha_j(x)=\sigma_j(\tr x)$ for a field isomorphism $\sigma_j$ (an isomorphism between two groups $\SL_2(\F_q)$ is the composition of a field isomorphism and a conjugation in $\mathrm{GL}_2$). So the traces of the elements of $A$-matrices whose reduction lies in $K_t$ belong to a subring $E$ as described after Lemma~\ref{sg}, of codimension $\gamma$ equal to the sum of the local codimensions; each constrained prime contributes at least $1$ to $\gamma$, and $[G_Q:K_t]\le2^{4\gamma}$. Fix $\kappa=0.19$. If $\gamma>\ell_0(\kappa)+4$, take $\ell=\gamma-1$: if $w,w'$ lie in the same coset of a conjugate of $K_t$ then $\tr(M_w^{-1}M_{w'})\in E$, so by Proposition~\ref{pairs} such a coset contains at most $2^{-\kappa\ell}F_\ell$ words of degree $\ell$ and $2^{-\kappa(\ell+1)}F_{\ell+1}$ of degree $\ell+1=\gamma$; Lemma~\ref{conv} gives $\mu_Q^{(n)}(gK_t)\le2\gamma\,2^{-\kappa(\gamma-1)}\le C[G_Q:K_t]^{-\kappa/5}$ for $n\ge\gamma$. Otherwise $[G_Q:K_t]$ is bounded by an absolute constant and the bound is trivial with a large $C$.

In all cases $\ell+1\le\log_2|G_Q|$ and $\gamma\le\log_2|G_Q|$, and the theorem follows with $\varepsilon_0=\frac16\min(\frac1{24},\frac{\kappa}5)$.
\end{proof}

\section{Proof of Theorem~\ref{B}}
\begin{lemma}[flattening for one factor]\label{A4} For every $\varepsilon>0$ there are $\delta>0$ and $C_\varepsilon$ such that for every even $q\ge4$ and all probability measures $\mu,\nu$ on $G=\SL_2(\F_q)$ with $\|\mu\|_2>|G|^{-1/2+\varepsilon}$ and $\mu(gH)<|G|^{-\varepsilon}$ for every $g$ and every proper subgroup $H$,
\[\|\mu*\nu\|_2\le C_\varepsilon\,\|\mu\|_2^{1/2+\delta}\|\nu\|_2^{1/2}.\]
\end{lemma}
\begin{proof} This is the argument of Bourgain and Gamburd \cite{BG}, in the form given in \cite[Section~3.1]{Va}. By the product theorem \cite{PS,BGT}, valid in every characteristic, there are absolute $\varepsilon_1>0$, $c>0$ such that every generating set $S$ of $G$ satisfies $|S^3|\ge c|S|^{1+\varepsilon_1}$ or $S^3=G$. Suppose the conclusion fails with $K=\|\mu\|_2^{-\delta}\le|G|^{\delta/2}$. By \cite[Lemma~15]{Va} (valid in any group; it rests on the non-commutative Balog--Szemer\'edi--Gowers theorem \cite{Tao}) there is a symmetric $S\subset G$ with $|S|\ll K^R\|\mu\|_2^{-2}<K^R|G|^{1-2\varepsilon}$, $|S^3|\ll K^R|S|$ and $\min_{g\in S}(\tilde\mu*\mu)(g)\gg1/(K^R|S|)$, $R$ absolute. The last property gives $|S\cap gH|/|S|\ll K^R\max_h\mu(hH)<K^R|G|^{-\varepsilon}$ for every proper $H$ and, with $H=\{1\}$, $|S|\gg K^{-R}|G|^{\varepsilon}$. For $\delta$ small and $|G|$ large, $S$ is contained in no proper subgroup, so it generates $G$; then $|S^3|\ge c|S|^{1+\varepsilon_1}$ or $|S^3|=|G|>K^{-R}|G|^{2\varepsilon}|S|$, and both contradict $|S^3|\ll K^R|S|$ when $\delta$ is small enough in terms of $\varepsilon,\varepsilon_1,R$. Finitely many $q$ are absorbed in $C_\varepsilon$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{B}] Let $G=\SL_2(A/P)$, $q=|P|$, $\mu_P$ the image of $\mu$, $n_0=\lceil\log_2|G|\rceil$. Every proper subgroup of $G$ has index $\ge q+1>|G|^{1/3}$, so by Theorem~\ref{A}, for $q$ large, $\mu_P^{(n)}(gH)<|G|^{-\varepsilon}$ for all proper $H$, all $g$ and all $n\ge n_0$, with $\varepsilon=\varepsilon_0/4$; in particular $\|\mu_P^{(n_0)}\|_2^2\le\max_g\mu_P^{(n_0)}(g)\le|G|^{-\varepsilon}$. The norms $\|\mu_P^{(n)}\|_2$ are non-increasing in $n$. As long as $\|\mu_P^{(n)}\|_2>|G|^{-1/2+\varepsilon}$, Lemma~\ref{A4} with $\mu=\nu=\mu_P^{(n)}$ gives $\|\mu_P^{(2n)}\|_2\le C_\varepsilon\|\mu_P^{(n)}\|_2^{1+\delta}\le\|\mu_P^{(n)}\|_2^{1+\delta/2}$ for $q$ large. After a bounded number $k$ of doublings, $\|\mu_P^{(n_1)}\|_2\le|G|^{-1/2+\varepsilon}$ with $n_1=2^kn_0$.

For real $\theta$ let $\mu_\theta=\sum_cz_0^{\deg c}e^{i\theta\deg c}\delta_{M_c}$ (reduced modulo $P$). Pointwise $|\mu_\theta^{(n)}|\le\mu_P^{(n)}$, hence $\|\mu_\theta^{(n)}\|_2\le\|\mu_P^{(n)}\|_2$. By the Plancherel formula, for every function $f$ on $G$ and every irreducible $\beta$, $\|\beta(f)\|_{\mathrm{op}}^2\le\|\beta(f)\|_{\mathrm{HS}}^2\le|G|\,\|f\|_2^2/\dim\beta$, where $\beta(f)=\sum_gf(g)\beta(g)$; and $\dim\beta\ge q-1$ for $\beta$ non-trivial. Therefore $\|\beta(\mu_\theta)^{n_1}\|\le|G|^{-1/6+2\varepsilon}$ for all $\theta$ (for $q$ large). Put $\mathcal L(z)=z\sum_{\deg c=1}\beta(M_c)+z^2\sum_{\deg c=2}\beta(M_c)$, so that $\mathcal L(z_0e^{i\theta})=\beta(\mu_\theta)$ and $\sum_{w\in W_d}\beta(M_w)$ is the coefficient of $z^d$ in $(1-\mathcal L(z))^{-1}$. For $|z|=rz_0$, $r\ge1$, $\mathcal L(z)^n=\sum_{m=n}^{2n}r^mA_m$, where $A_m$ is a Fourier coefficient in $\theta$ of $\beta(\mu_\theta)^n$; hence $\|\mathcal L(z)^{n_1}\|\le(n_1+1)\,r^{2n_1}|G|^{-1/6+2\varepsilon}$. Since $n_1\le2^{k+1}\log_2|G|$, there is an absolute $\eta>0$ such that this is $\le\frac12$ and $2n_1(1+\eta)^{2n_1}\le|G|^{1/10}$ for $r\le1+\eta$ and $q$ large. As $\|\mathcal L(z)\|\le r^2$, we get $\|(1-\mathcal L(z))^{-1}\|\le2\sum_{j<n_1}\|\mathcal L(z)^j\|\le|G|^{1/10}\le|P|^{3/10}$ on $|z|=(1+\eta)z_0$, and Cauchy's inequality together with $z_0^{-d}\le\varphi_0F_d$ concludes.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{exp}] The row vector $(1,0)M_w$ has first coordinate $K(w)$. Let $q=|P|$ and $f(v)=(-1)^{\operatorname{res}(av_1/P)}$ on the $q^2-1$ non-zero row vectors $v=(v_1,v_2)$ modulo $P$. Since $a\not\equiv0$, $v_1\mapsto\operatorname{res}(av_1/P)$ is a non-zero linear form on $A/P$, so $\sum_{v_1\ne0}f=-1$ for each $v_2$; the $q-1$ vectors with $v_1=0$ contribute $1$ each. Hence $\sum_vf(v)=q-1-q=-1$, and $f=m+f^0$ with $m=-1/(q^2-1)$ and $f^0$ of mean zero, $\|f^0\|_2\le\|f\|_2\le q$. The group acts transitively on the non-zero vectors, so $f^0$ lies in a sum of non-trivial irreducible representations; the constant $m$ contributes $mF_d$, and for $f^0$ we use Theorem~\ref{B} and evaluate at the point $(1,0)$. In particular the sum is asymptotic to $-F_d/(|P|^2-1)$ as $d\to\infty$; it does not tend to $0$ relative to $F_d$.
\end{proof}

\section{Square-free moduli: a conditional statement}\label{sqf}
For $B\ge1$ let $\mathcal Q_B$ be the set of square-free $Q$ prime to $T(T+1)$ all of whose prime factors have a degree $L$ with $\Omega(L)\le B$ ($\Omega$: number of prime factors with multiplicity). Varj\'u's flattening theorem for products \cite[Theorem~3]{Va} is stated for arbitrary probability measures under assumptions (A0)--(A5). For $G_Q$: (A2), (A3) hold; (A4) is Lemma~\ref{A4}; (A5) holds with $2+\Omega(L)$ classes ($\{1\}$; maximal tori and Sylow $2$-subgroups; Borel subgroups; conjugates of $\SL_2(\F_{2^k})$, $k\mid L$, $1<k<L$, ordered by $\Omega(k)$), by Dickson's classification. Assumption (A1), which bounds the number of isomorphic factors, fails for $G_Q$; in the proof of \cite{Va} we found it used only to bound the product of the factors of bounded size, which here is bounded because there are finitely many irreducibles of each degree. \emph{If} the conclusion of \cite[Theorem~3]{Va} holds for the groups $G_Q$, $Q\in\mathcal Q_B$, then the proof of Theorem~\ref{B} (with Theorem~\ref{A} strengthened to constant $1$ for subgroups of bounded index, which follows from the fact that the words generate $G_Q$ \cite{D1}) gives: for $Q\in\mathcal Q_B$ and $\beta$ irreducible and non-trivial on every factor, $\|\sum_{w\in W_d}\beta(M_w)\|\le C|G_Q|^{1/10}(1+\eta)^{-d}F_d$ with $\eta=\eta(B)>0$. We do not claim this statement: the reading of \cite{Va} on which it rests has not been checked independently.

\section{Numerical checks}
Ancillary file: \texttt{VERIF\_escape.py} (pure Python, self-contained, no argument; a few minutes). These computations test the lemmas in small degree; they are not part of the proofs.
\begin{itemize}
\item Identities \eqref{id} (4000 random cases); $K(w)$ monic of degree $\deg w$ and the other entries of smaller degree, all words of degree $\le8$.
\item Lemma~\ref{sg}, diagonal and subfield cases for one pair: all pairs of irreducibles of degree $L=3,\dots,7$ and all field isomorphisms ($2944$ cases); the bound is attained for $L$ odd.
\item Lemma~\ref{mult}, first statement, in the form ``$N(t)$ is at most the number of admissible pairs (d, divisor)'': all traces, $\ell=5,6,7$; largest ratio $0.952$.
\item Lemma~\ref{fus}: all $55\,856$ pairs of words of degree $3,4,5$ with distinct first letters.
\item Lemma~\ref{tn}: all pairs of distinct words of degree $2,\dots,6$ ($8380$ trace-zero pairs); no deviation.
\item Lemma~\ref{trois}: all triples for $\ell=3,4$, and $400\,000$ random triples for each of $\ell=5,6,7$; no exception. With a separate program (not in the archive) the lemma was checked for all triples up to $\ell=7$ ($9\,700\,027\,008$ triples at $\ell=7$).
\end{itemize}

\end{document}